\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=22mm,vmargin=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{185668}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Superpolynomial arithmetic lower bounds for subset sum polynomials},
 pdfauthor={Yilin Liu},pdfkeywords={arithmetic circuits, subset sum, random partitions, tensor rank}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\FF}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\title{Superpolynomial arithmetic lower bounds\\for subset sum polynomials}
\author{Yilin Liu}
\date{}
\makeatletter
\def\@maketitle{\begin{center}{\LARGE\@title\par}\vskip 0.65em{\large\@author\par}\end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Let $a_1,\ldots,a_n$ be independent uniform integers in $[M]$ with
$\log M=\Theta(n)$. Fix $0<\delta<1$. With high probability, every
coefficient of $z^t$ in $\prod_i(1+X_i z^{a_i})$ with at least
$2^{n^\delta}$ monomials has arithmetic border size at least
$\exp(\Omega((\log n)^{3/2}/(\log\log n)^{1/4}))$ over every field.
The bound holds for each cardinality layer meeting the same threshold
and for arbitrary nonzero weights on the monomials. We construct
distinct integers for which the balanced half-sum layer has
$2^{n-o(n)}$ terms and satisfies the same bound. We also estimate
the logarithm of one plus the number of solutions to within $O(\log n)$
simultaneously throughout compact subsets of the feasible interior.
For constrained integer partitions this gives a sharp threshold for
perfect partitions, uniqueness of the optimum above the threshold
and a Gaussian transition at fixed positive limiting bias.
\end{abstract}

\section{The results}

Write $a(S)=\sum_{i\in S}a_i$, $X^S=\prod_{i\in S}X_i$, and
\[
 F_t=\sum_{a(S)=t} c_S X^S,\qquad
 F_{k,t}=\sum_{\substack{a(S)=t\\|S|=k}} c_S X^S,\qquad c_S\in\FF^\times .
\]
The integers $k,t$ specify the cardinality and target. Write $Z_t,Z_{k,t}$
for the term counts. We allow free preprocessing of the $a_i$ and
measure the cost of the formal polynomial in the $X_i$. Logarithms
are binary unless written $\ln$.

Circuits have free affine inputs, binary addition, subtraction and
multiplication, unrestricted reuse and arbitrary intermediate degrees.
Border size is the least $s$ for which the polynomial lies in the
Zariski closure of size-$s$ outputs over $\overline{\FF}$. For a
degree-$k$ form we allow projection to degree $k$ before taking the
closure. For an inhomogeneous output we use all coefficients.

\begin{theorem}\label{th:main}
Let the $a_i$ be independent uniform integers in $[M]=\{1,\ldots,M\}$,
where $\log n=o(\log M)$. Fix $\eps>0$. With high probability
the following holds simultaneously over all targets, cardinalities,
fields and nonzero coefficients. If $Z_{k,t}\ge 2^{\eps n}$, then the
border size of $F_{k,t}$ is at least
\begin{equation}\label{eq:rate}
 2^{\Omega(\log n\,\sqrt D)},\qquad
 D=\min\left\{\frac{\log M}{\log n},
              \frac{\log n}{\sqrt{\log\log n}}\right\}.
\end{equation}
The same assertion holds for $F_t$ and the knapsack polynomial
$\sum_{a(S)\le t}c_S X^S$ if $Z_t\ge 2^{\eps n}$.
When $\log M=\Omega(n)$ the threshold in all three statements drops
to $2^{n^\delta}$ for any fixed $0<\delta<1$. More generally in this
range, for
$(\log n)^{2/3}(\log\log n)^{1/6}=o(\lambda)$ and $\lambda\le\log n$,
a threshold of $2^{2^\lambda}$ gives border size at least
$2^{\Omega(\lambda^{3/2}/(\log\lambda)^{1/4})}$.
\end{theorem}

For polynomial $M$ the coefficient recurrence has polynomial size
for unit coefficients. For $M=2^{\alpha n+o(n)}$ with $0<\alpha<1$,
the layer $k=\lfloor n/2\rfloor$ at either rounding of $a([n])/2$
has $2^{(1-\alpha+o(1))n}$ terms with high probability by
Theorem~\ref{th:entropy}. Corollary~\ref{cor:explicit} gives explicit
balanced instances.

The bounds also hold for the total number $s$ of products of two
nonconstants and divisions by nonconstants in exact rational circuits.
Linear combinations of the inputs and earlier outputs between these
operations cost $O((n+s+1)^2)$ gates in all. Translate to a common
regular point over $\overline{\FF}$ and expand through degree $n$.
At divisions solve successively for the homogeneous parts using the
invertible constant term of the denominator. Translating back recovers
the polynomial with only polynomial overhead.

\paragraph{An entropy estimate.}
Set $x_i=a_i/M$, $v(x)=(1,x)$, $f_\theta(x)=\log(1+2^{\theta\cdot v(x)})$. For $y=(\rho,\tau)$ put
\[
 H_a(y)=\inf_{\theta\in\mathbb R^2}
   \left(\sum_{i=1}^n f_\theta(x_i)-n\theta\cdot y\right),\qquad
 \mathcal R=\{0\le\rho\le1,\quad\rho^2/2\le\tau\le\rho-\rho^2/2\}.
\]
Write $\HH(y)$ for the same infimum with the sum replaced by
$\int_0^1 f_\theta(x)\,dx$ and $n$ by $1$, setting $\HH=0$ outside
$\mathcal R$. Use $z_+=\max(z,0)$.

\begin{theorem}\label{th:entropy}
Under the hypotheses of Theorem~\ref{th:main}, fix a compact set
$\mathcal K\subset\operatorname{int}\mathcal R$ and $0<\delta<1$.
Except with probability $O_{\mathcal K}(n^{-4})$, uniformly for $y=(k/n,t/(nM))\in\mathcal K$,
\begin{equation}\label{eq:emp}
 \log(1+Z_{k,t})=(H_a(y)-\log M)_++O_{\mathcal K}(\log n).
\end{equation}
Every such layer with $Z_{k,t}\ge2^{n^\delta}$ satisfies~\eqref{eq:rate}.
Moreover, over all $0\le k\le n$ and $0\le t\le nM$,
\[
 \max_{k,t}\left|\frac{\log(1+Z_{k,t})}{n}-
    \left(\HH(k/n,t/(nM))-\frac{\log M}{n}\right)_+\right|
 \ \longrightarrow\ 0\quad\text{in probability}.
\]
\end{theorem}

Sasamoto, Toyoizumi and Nishimori~\cite[Section~5]{STN} obtained
the factor $2^{H_a(y)}$ in a saddle point approximation for fixed
cardinality. Our estimate controls all the indicated integer coefficients
at once. To prove it, we round the integers, then group subsets of
equal rounded sum. Additional pairs convert many attainable sums
into consecutive integers. We preserve enough information about the
individual solutions to apply Euclidean tensor prices~\cite{E} and
the support entropy inequality of Zhu and Ren~\cite{ZR}. Section~\ref{sec:partition}
addresses questions of Borgs, Chayes, Mertens and Pittel~\cite{Phase}.

\section{Entropy and simultaneous upper bounds}\label{sec:upper}

Write $h(p)=-p\log p-(1-p)\log(1-p)$ by continuity at the endpoints.
The possible integrals $\int_0^1 p(x)v(x)\,dx$, $0\le p\le1$, fill
$\mathcal R$, by selecting leftmost and rightmost intervals and mixing.
For $y$ in its interior,
\[
 \HH(y)=\max_{\int pv=y}\int_0^1 h(p(x))\,dx,\qquad
 p(x)=\frac{2^{\theta\cdot v(x)}}{1+2^{\theta\cdot v(x)}}
\]
at the minimizing $\theta$. Indeed $f_\theta(x)$ is the maximum of
$h(p)+p\theta\cdot v(x)$, and differentiation gives the constraints.
The minimum exists because $\int (\theta\cdot v)_+ -\theta\cdot y$
is at least $\|\theta\|$ times the distance to the boundary. On the
boundary take $\theta$ to infinity along an outward normal. The linear
form vanishes on a null set, so the infimum is zero by dominated
convergence. Outside, separation gives infimum $-\infty$ before setting
the value to zero. Thus $\HH$ is continuous, by concavity in the
interior and upper semicontinuity at the boundary.

Write $H_{a,A}$ for the minimum restricted to $\|\theta\|\le A$.
For fixed $A$, dividing by $n$ gives uniform convergence in probability
to the corresponding population minimum. Indeed, for any fixed
accuracy a finite net in $\theta$ and Hoeffding's inequality give
failure $e^{-\Omega(n)}$ since the integral and grid means differ by
$O_A(1/M)$. On a compact $\mathcal K\subset\operatorname{int}\mathcal R$
one fixed $A$ suffices for the unrestricted minima, by the distance
bound on a large sphere and convexity. The positive parts of the
population minima decrease uniformly to $\HH$ on $[0,1]^2$ by Dini's
theorem.

For the probabilistic proofs of Theorems~\ref{th:main} and~\ref{th:entropy}
we may assume $M\le4^n$. Otherwise, with failure probability at most
$3^n/M$, no nonzero ternary vector annihilates $a$, by exposing one
entry. All counts are then at most one and $H_a\le n$.

Use $n$ consecutive bins of length $m=\lfloor M/n\rfloor$, starting
at $1$. The chance of any leftover entry is at most $n^2/M$. Conditional
on bin labels, the entries are independent and uniform in their bins.
Let $z_i$ be the midpoint of the bin containing $a_i$, divided by $M$.
Then $\sum_i|z_i-x_i|\le1/2$.

\begin{lemma}\label{lem:up}
For fixed $A$, except with probability $O_A(n^{-4})$, for every $y=(k/n,t/(nM))$,
\[
            \log(1+Z_{k,t})\le(H_{a,A}(y)-\log M)_++O_A(\log n).
\]
\end{lemma}
\begin{proof}
Condition on the labels. Replace $x_i$ by $z_i$ in $H_{a,A}$, changing
it by $O_A(1)$. For fixed $k,t$ let $H$ be the resulting value and
$\theta$ a minimizer. Call a Boolean row a candidate if its size is $k$
and its midpoint sum is within one of $t/M$. Under the product law
with bit probabilities $p(z_i)$ given by $\theta$, each candidate
has mass $2^{-H+O_A(1)}$. Every hit is a candidate. Any $j$ rows independent over $\mathbb Q$
hit simultaneously with probability at most $m^{-j}$ by exposing all
but $j$ pivot entries. Thus the expected number of ordered independent
hitting tuples is at most $B^j$ for $B=2^{H+O_A(1)}/m$.

Call $j$ linearly independent rows exceptional if a combination using
at least $s_0$ of them is Boolean. For $j\le l=\lfloor n/2\rfloor$
the expected count of exceptional hitting tuples is at most
$2^{-Cn}B^j$ for any prescribed $C$, by choosing $s_0$ large enough.
Indeed, sample the rows independently from the product law. Guess
$j$ pivot columns and the Boolean output there, in at most $2^{n+j}$
ways. Exposing those columns determines the combination. In each
remaining column it is Boolean with probability $O_A(s_0^{-1/2})$.
To see this, express each bit as a mixture using a fair bit with
probability bounded below. Except with exponentially small probability
there are $\Omega_A(s_0)$ fair bits among the nonzero terms. Flip
signs by complementing bits. For either output the level set is an
antichain, so Sperner's bound applies. The remaining columns are
independent. Converting the product masses back to counts proves
the estimate.

Set $U=n^{s_0+5}\max(1,B)$. If $Z_{k,t}>U$, sample $l$ rows uniformly
with replacement from the hits. Until an exceptional prefix occurs,
the span of an independent prefix contains at most
$\sum_{i<s_0}\binom li 2^i$ Boolean rows, by injective coordinate
projection on each span of $i$ rows. Hence with probability at least
$1/2$ we obtain an exceptional independent prefix or $l$ independent
rows. Count such prefixes, dividing the counts of length $j$ by $U^j$
instead of $Z_{k,t}^j$, and take expectations. The probability of
$Z_{k,t}>U$ is at most
\[
         2(B/U)^l+2^{1-Cn}\sum_{j=1}^l(B/U)^j .
\]
Taking $C$ large enough to sum over $(n+1)(nM+1)$ tests gives
failure $O(n^{-4})$, including leftovers.
\end{proof}

\section{A circuit bound from collisions}\label{sec:price}

Let $d=2r$ and $C\subseteq[q]^d$ be nonempty. For $|I|=r$ set
$P_I(C)=|\{(x,y)\in C^2:x_I=y_I\}|$. The array on $d$ blocks
records the coefficients of products of one variable per block.
For a multilinear target given by a degree-$k$ projection we can fix
any inclusion and exclusion pattern at polynomial cost. Set excluded
variables to zero and multiply the prescribed ones by a common marker.
Extract the power equal to their number. It suffices to keep homogeneous
parts through degree $k$ at each gate and interpolate over $\overline{\FF}$.
This works for any fixed number of markers of polynomial degree.
Extraction is linear on all forms and hence preserves the corresponding
closure inclusion even when approximating outputs are not multilinear.

\begin{lemma}\label{lem:price}
Suppose $d\to\infty$, $w=\log q$, $L\ge1$ and
\[
 |C|\le L q^r,\qquad \max_{|I|=r}P_I(C)\le L |C|^2/q^r .
\]
If $(d+\log L)\sqrt{\log d}\le c w$ for a sufficiently small
absolute $c>0$, any array supported exactly on $C$ in the closure
of size-$s$ circuit coefficient arrays satisfies
$\log s=\Omega(w\sqrt d)$ over every field.
\end{lemma}
\begin{proof}
We apply \cite[Theorem 2.1, Lemmas 2.3 and 3.1,
Proposition 2.4, Theorem 5.1]{ZR}. All entropies below are in bits. Let $G_i$ be independent standard
normals, $G_{(1)}\ge\cdots\ge G_{(d)}$ their decreasing order and
$W=\sqrt{2\pi}\,\E G_{(1)}=O(\sqrt{\log d})$.
Since $d\ge4$ eventually and the support is nonempty, $s\ge1$.
The array lies in the closure of sums of matrices indexed by
$A\subseteq[d]$ with $d/3<|A|\le2d/3$, each of rank at most $s$
across $A\mid A^c$. For every $m$ the transfer lemma gives a
prime-field tensor supported on at least half of $C^m$ and nowhere
else, with the copies grouped by coordinate. At the sites $e_i$ of
the standard basis its Euclidean price is at most
\begin{equation}\label{eq:upper}
 m\left((d-1)w+\frac{3\log s}{\sqrt d}+dW\right)+O(\log(m+1)).
\end{equation}
Indeed, in the network comparison of \cite[(11)]{ZR} place the two
tables of each matrix factorization at the centroids of their groups.
A group of size $a$ pays $w\sqrt{a(a-1)}\le w(a-1/2)$ for its external
indices. The internal index of size $s$ travels a distance
$\sqrt{1/a+1/(d-a)}\le3/\sqrt d$. With at most $2^d$ summands the extra cost is at most $dW$ per copy.
The implicit constant in~\eqref{eq:upper} may depend on the original
format, fixed as $m\to\infty$.

Let $X$ be uniform on the transferred support. Its projection onto
any $r$ positions has collision probability at most
$4(L/q^r)^m$, by counting pairs before restriction. Hence
\[
 H(X_I)\ge mrw-m\log L-2,\qquad H(X)\le mrw+m\log L .
\]
The support entropy inequality \cite[(27)]{ZR} bounds the price below
by $\sqrt{2\pi}$ times the expected sum of the entropy increments of
$X$ in decreasing Gaussian order, each multiplied by its corresponding
$G_{(i)}$. Compared with $mw$ for each of the first $r$ increments
and zero thereafter, the total absolute change is at most
$3m\log L+4$, since each increment lies in $[0,mw]$ and the first
$r$ sum to $H(X_I)$ for the corresponding $I$. Thus the price is at least
\[
 mw\sqrt{2\pi}\,\E\sum_{i\le r}G_{(i)}
        -O((m\log L+1)\sqrt{\log d}).
\]

By \cite[(19)--(20) and Lemma A.1]{ZR} the normalized Gaussian sum
$\sqrt{2\pi}\,\E\sum_{i\le r}G_{(i)}$ is at least $d-\pi/4$.
Compare with~\eqref{eq:upper}, divide by $m$ and let $m\to\infty$ to get
\[
  \frac{3\log s}{\sqrt d}\ge(1-\pi/4)w-dW-O(\log L\sqrt{\log d}).
\]
The right side is $\Omega(w)$ by hypothesis.
\end{proof}

\begin{corollary}[Explicit balanced instances]\label{cor:explicit}
For all large even $n$ in the range of Theorem~\ref{th:main} one can
construct in polynomial time distinct $a_i\in[M]$ with even total
$2t$ and $Z_{n/2,t}=2^{n-o(n)}$ for which $F_{n/2,t}$ satisfies
\eqref{eq:rate} over every field for all nonzero coefficients.
\end{corollary}
\begin{proof}
Take a prime $n^{1/3}\le q\le 2n^{1/3}$ and let $d=2r$ be a
sufficiently small constant times $D$, rounded so $r\equiv n/2\pmod2$.
Let $H$ be the first $r$ rows of a Vandermonde matrix on $d$ distinct
points of $\mathbb F_q$, starting with the all-ones row. Every $r$
columns are independent. Hence $C=\ker H$ has $q^r$ words and every
$r$ coordinates determine a word, giving $L=1$ in Lemma~\ref{lem:price}.

Use base $n^3$ with one private digit per block and $r$ check digits.
In block $i\le d$ the $q$ choices have check vector $H_i x\bmod q$
in least nonnegative residues, where $H_i$ is column $i$ and
$x\in\mathbb F_q$. Add one block per check $j$, with check vectors
$hqe_j$ for $0\le h\le d$. Each integer has private digit one in
its own block and zero in the others. All are distinct, and no subset
can create a carry. Target one in every private digit and $dq$ in
each check. The solutions are exactly the words of $C$ with unique
completions. They use $k_0=d+r$ of $N=dq+r(d+1)$ integers $w_i$.

Fix one solution $S_0$. Use the integers $(N+1)w_i$ and a second
copy increased by $N-k_0$ on $S_0$ and by $k_0$ elsewhere. In the
second copy fix the complement of $S_0$. The shifts on the two sides both total
$k_0(N-k_0)$. Thus a choice in the first copy gives half the total
with $N$ entries exactly when it solves the original instance. The shifts preserve distinctness.

Pad with two consecutive runs of $h=n/2-N$ larger integers each.
Here $h$ is even and $N=o(n)$. For two equally summing $h/2$-subsets
$E,F$ of the first run, select $E$ and the complement of the translate
of $F$ in the second run. This halves both size and sum. There are
at least $\binom{h}{h/2}^2/(h^2+1)=2^{n-o(n)}$ choices by
Cauchy--Schwarz. The bit length is at most $6d\log n+O(\log n)$,
so all integers fit. Fix the padding and second copy as above and
set the check-block variables to one. Each word has a unique
completion, so the visible array has support $C$. Apply
Lemma~\ref{lem:price}.
\end{proof}

\section{From projected collisions to consecutive sums}\label{sec:groups}

For counting set $d=r=0$, $q=1$. For circuit bounds use the parameters
\[
 q=\lfloor 2^{\lambda/2}\rfloor,\qquad
 d=2r=2\left\lfloor c_0\min\left\{
 \frac{\log M}{\lambda},\frac{\lambda}{\sqrt{\log\lambda}}\right\}
 \right\rfloor.
\]
Here $c_0>0$ is a small absolute constant and $\lambda$ is as in
Theorem~\ref{th:main}, for instance $\lambda=\delta\log n$. Then $dq=o(n)$,
$d\to\infty$ and $n^{\omega(1)}\le q^r\le\sqrt M$. Indeed
$\log(q^r)\asymp\min\{\log M,\lambda^2/\sqrt{\log\lambda}\}$.
Lemma~\ref{lem:price} applies when $\log L\le d+O(\sqrt{\log n})$.

Designate $d$ visible blocks of $q$ entries and $P=\lceil C_0\log n\rceil$
pairs, for a sufficiently large constant $C_0$. Call the remaining
$N=n-dq-2P$ entries hidden. Condition only on these entries avoiding
leftovers and on their bin labels. All other entries remain uniform
on $[M]$. A type specifies the size of a hidden subset and the sum
of its labels, so its normalized midpoint sum $u=\sum_{i\in S}z_i$
is fixed. Split each type in lexicographic order on incidence vectors
into groups of $B=\lceil M/q^r\rceil$ subsets, ignoring the last
incomplete group.

\begin{lemma}\label{lem:interval}
With failure probability $O(n^{-4})$, in every type at least half the
full groups have the following property. For every integer $t$ with
\[
                 |t/M-u-(P+d)/2|\le 1 ,
\]
one can choose one entry from each pair so that the words selecting
one entry per visible block and admitting a completion in the group
to sum $t$ form a nonempty set satisfying Lemma~\ref{lem:price} when
$d>0$. For $d=0$ we require only that the group and the pairs attain $t$.
\end{lemma}
\begin{proof}
Fix a group. A configuration is a visible word and a hidden subset
in this group. There are $Q=q^dB\asymp Mq^r$ configurations. All
their sums lie in $[M(u-1),M(u+d+1)]$. Let $N_s$ count those of
sum $s$ and $Y_s$ be the average over $r$-sets $I$ of visible blocks
of the number of ordered pairs of these configurations agreeing on $I$.

\emph{Two ranks.}
Fix $I$. Draw two uniform configurations independently
and condition on agreement on $I$. Let $V$ be the difference of their incidence
rows and $U$ its visible part. Their maximum atom sizes are respectively
at most $1/(Bq^r)$ and $1/q^r$, by fixing the first configuration.
For $\ell=\lceil\sqrt{\log n}\rceil$ draw $\ell$ independent such
pairs, independently of all entries given the labels. If the matrix
of visible rows has rational rank $a$ and the full matrix has rank
$a+b$, the probability of equal sums in all pairs, conditional on
the rows, is at most $M^{-a}m^{-b}$. Indeed one can extend $a$
independent visible columns to a basis by $b$ hidden columns and
expose all entries except these pivots.

Now average this bound over the rows. A $j$-dimensional subspace
contains at most $3^j$ ternary vectors by projection on independent
coordinates. Given preceding rows, a new visible rank contributes
a factor $1/M$. An increase in full rank alone contributes $1/m$
and has probability at most $3^\ell/q^r$. No rank increase has
probability at most $3^\ell/(Bq^r)$. These three cases exhaust the
possibilities, since a visible rank increase forces a full rank
increase. There are $QBq^r$ ordered pairs agreeing on $I$. Expanding
the moment for fixed $I$ and using convexity to average over $I$ gives
\[
 \E\left(\frac{\sum_sY_s}{Q}\right)^\ell
 \le\left[Bq^r\left(\frac1M+\frac{3^\ell}{mq^r}
                         +\frac{3^\ell}{Bq^r}\right)\right]^\ell .
\]
Put $T=2^{C_1\ell}(1+n/q^r)$ for large $C_1$. Since $Bq^r\le2M$
and $M/m\le2n$, Markov's inequality gives $\sum_sY_s\le TQ$ except
with probability $O(n^{-12})$. Here $\log T=O(\log n)$ in both
cases and $\log T=O(\sqrt{\log n})$ when $d>0$.

\emph{Many good sums.}
Remove sums with $Y_s>4TN_s$ or $N_s<q^r/T$. The first test costs
at most $Q/4$ configurations and the second costs $O(M(d+1)q^r/T)=o(Q)$.
For each remaining sum let $C_s$ be its visible words.
Cauchy--Schwarz on the $I$-projections gives $N_s^2/q^r\le Y_s$.
The sum of squared multiplicities of complete words is also at most
$Y_s$. Thus
\[
 N_s/(4T)\le N_s^2/Y_s\le |C_s|\le N_s\le4Tq^r,\qquad
 P_I(C_s)\le 2^dY_s.
\]
Hence $L=O(2^dT^4)$ suffices. The set $G$ of remaining sums has
size $\Omega(M/T)$.

\emph{Filling an interval.}
Each fresh pair allows a choice between a baseline and that baseline
plus a shift. Until the end we subtract the common total of the
baselines. The shift can be either sign of the absolute difference
$A$, whose mass at each integer in $[0,M/2]$ lies between $1/M$ and
$2/M$. We use successive batches of $O(\log n)$ pairs with failure
$O(n^{-12})$ per batch. This use of random translates is related to
the covering argument of \cite{RSS}.

First replace $G$ successively by $G\cup(G+A)$ until an interval
$[v,v+M/4]$ contains $cM$ points, for small fixed $c>0$. Until then
$\E|G\cap(G+A)|\le10c|G|$ by counting possible predecessors of
each point. Thus each step grows the set by a factor at least $3/2$
with conditional probability at least $1/2$. Only $O(\log n)$
such increases are possible since the span is $O(M\log n)$ and
$T$ is polynomially bounded. A binomial tail bound suffices.

Each integer in $J=[v+M/4,v+M/2]$ is now hit by a single positive
translate with probability at least $c$. With $p=n^{-12}$, take
enough pairs to leave at most $Mp^4$ holes except with probability
$p$, by expectation and Markov's inequality. Next collect
$\lceil\log n\rceil$ pairs of shifts, one of each sign, with magnitudes
at most $M/16$. Rejection from a fresh batch succeeds by a binomial
tail bound and the accepted magnitudes have atom sizes $O(1/M)$.
In each round add both translates, using one shift of each sign.
For $x$ in the left half of $J$ use the predecessor $x+A_-$ under
the negative shift, and on the right use $x-A_+$ under the positive
shift, where $A_\pm$ are the magnitudes. This predecessor stays in
$J$ and must be missing for a hole to survive. With $\beta M$ holes
the expected number remaining is $O(\beta^2 M)$.
Except with probability $O(p^2)$ per step, $\beta$ is therefore
replaced by at most $\beta^2/p^2$. Iterating from $p^4$ leaves
fewer than one hole since $M\le4^n$.

A further batch supplies a constant number of positive shifts in
$[M/32,M/16]$ sufficient to extend $J$ by overlapping translates to
$M$ consecutive integers. Restore the common translation, choosing
one entry of every unused pair in these batches. If $P_0$ pairs
were allocated so far, all sums lie in $M[u-1,u+d+P_0+1]$.
Take $H=P-P_0\ge5(P_0+d)+20$ with $H\ge C\log n$ for large $C$.
The sums of the minima and maxima of these last pairs are respectively
below $2MH/5$ and above $3MH/5$ except with probability $O(p)$ by
Hoeffding's inequality. These two translates bracket the required
interval. Switching one pair at a time moves the interval of $M$
integers by at most $M$, covering every target.

In each type the expected fraction of failing groups is $O(p)$.
Markov's inequality and a union bound over $O(n^3)$ types prove
the claim, including the probability of a leftover entry.
\end{proof}

\paragraph{Extracting the array.}
For $d>0$ fix a good group, an indicated target and its pair choices.
Let $k$ be the total cardinality. Restrict $F_{k,t}$ to those pair
choices. A group is the intersection of its type with an interval
of Boolean strings. Following the two boundary paths in the binary
tree splits the interval into at most $2N+1$ disjoint prefix classes.
For each class enforce its fixed bits as in Section~\ref{sec:price}. On hidden
indices substitute $\xi_i z w^{b_i}$, with $b_i$ the label, retaining
these factors also for prescribed inclusions. Extract the powers of
$z,w$ specifying the type and sum over the classes. Distinct completions
of a word give distinct monomials in the $\xi_i$ with nonzero
coefficients. For generic scalars over $\overline{\FF}$ the resulting
visible array therefore has exactly the desired support. All marker
degrees are polynomial. Lemma~\ref{lem:price} and the projection
observation give $\log(s+n)=\Omega(\lambda\sqrt d)$ for initial
border size $s$.

\section{From entropy to exact coefficients}\label{sec:exact}

\paragraph{An exchange argument.}
For $z_1,\ldots,z_N\in[0,1]$ write $\sigma(S)=\sum_{i\in S}z_i$
and $R=\max_i z_i-\min_i z_i$. Suppose the extreme values of
$\sigma$ on $j$-subsets bracket $\tau$ with margin $cN$ on both
sides, for fixed $c>0$. We claim that for some $\|\theta\|=O_c(1)$,
\begin{equation}\label{eq:exchange}
 \log\#\{S:|S|=j,\ |\sigma(S)-\tau|\le R/2\}
 \ge\sum_{i=1}^N f_\theta(z_i)-\theta\cdot(j,\tau)-O_c(\log N).
\end{equation}

Give each $j$-subset probability proportional to $2^{\beta(\sigma(S)-\tau)}$.
Choose $\beta$ so that $\PP(\sigma(S)\ge\tau)=1/2$. This is possible
with $|\beta|\le2/c$ by continuity, since at the two endpoints a
single extreme term outweighs all terms on the opposite side.

Draw $S,T$ independently from this law. Conditional on their intersection
and symmetric difference, all ordered splits of the difference into
equal parts are equiprobable. Randomly order $S\setminus T$ and
$T\setminus S$ independently and concatenate. The resulting permutation
of the difference is conditionally uniform. Slide a window of half
its length from the first half to the last, adjoining the intersection
throughout. Pad the path at $T$ to $N$ steps. Each set on it has
the original marginal law. With probability $1/2$ exactly one endpoint
has sum at least $\tau$. At a crossing one of the adjacent sums lies
within $R/2$ of $\tau$, since an exchange changes the sum by at most
$R$. A union bound gives the event in~\eqref{eq:exchange} probability
at least $1/(2N+2)$.

Write $\prod_i(1+u2^{\beta z_i})=\sum_h e_hu^h$. By Newton's
inequalities the coefficients are log concave, so $u=e_{j-1}/e_j$
makes $e_ju^j$ a largest term. Counting ways to add an element gives
$|\log(e_j/e_{j-1})-\log((N-j+1)/j)|\le|\beta|$. Since $j,N-j\ge cN$,
$\theta=(\log u,\beta)$ is bounded. The normalizing sum
$2^{-\beta\tau}e_j$ is therefore at least
$2^{\sum_i f_\theta(z_i)-\theta\cdot(j,\tau)}/(N+1)$, while each
weight in the event is bounded. This proves~\eqref{eq:exchange}.

\begin{proof}[Proof of Theorem~\ref{th:entropy}]
Use Section~\ref{sec:groups} and set $j=k-P-d$, $\tau=t/M-(P+d)/2$.
Uniformly on $\mathcal K$, the hidden midpoints meet the margin
condition above except with probability $O(n^{-4})$. Indeed, for
$j/N=\rho'$ the extreme sums divided by $N$ are within any fixed
accuracy of $\rho'^2/2$ and $\rho'-\rho'^2/2$ with exponentially
small failure. This follows by summing the order statistics, using
Hoeffding's inequality on a fixed fine grid for the empirical
distribution. Rounding costs at most $1/(2n)$ per entry and
$(j/N,\tau/N)=y+o(1)$.

Compare the right side of~\eqref{eq:exchange} with the original
objective at the same bounded $\theta$. Rounding costs $O(1)$ and
the omitted entries and target shift cost $O_{\mathcal K}(P+dq)$.
Since the midpoint sum is fixed within a type, some type with
$|u-\tau|\le1/2$ and cardinality $j$ has at least
\[
                  2^{H_a(y)-O_{\mathcal K}(\log n+dq)}
\]
members, by pigeonholing over the polynomially many types. If
$H_a(y)-\log M\ge C_{\mathcal K}(\log n+dq)$ for a large enough
constant, it has at least
$2^{H_a(y)-\log M-O_{\mathcal K}(\log n+dq)}$ good full groups by
Lemma~\ref{lem:interval}. Each gives a different solution at $k,t$.

For $d=0$ this is the desired lower bound, with the trivial estimate
below the cutoff. Together with Lemma~\ref{lem:up} it gives
\eqref{eq:emp} with failure $O(n^{-4})$. For $d>0$ take
$\lambda=\delta\log n$. Then $\log n+dq=o(n^\delta)$, so
\eqref{eq:emp} puts every indicated large layer above the cutoff.
One good group gives the array of Section~\ref{sec:groups}. Since
$d=\Theta_\delta(D)$, its lower bound yields~\eqref{eq:rate}.
For global convergence take $\mathcal K=\{\HH\ge\gamma\}$ for
arbitrarily small fixed $\gamma>0$. Outside this set use
Lemma~\ref{lem:up} with a sufficiently large fixed cap and the
uniform population approximation of Section~\ref{sec:upper}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By Theorem~\ref{th:entropy} every layer with at least $2^{\eps n}$
terms lies in $\{\HH\ge\eps/2\}$ with high probability.
When $\log M\ge cn$ for fixed $c>0$, Lemma~\ref{lem:up} with a
large fixed cap bounds counts outside $\{\HH\ge c/2\}$ by a polynomial.
On this compact set the extraction also applies for general $\lambda$,
since $\log n+dq=o(2^\lambda)$ and
$\lambda\sqrt d\asymp\lambda^{3/2}/(\log\lambda)^{1/4}$ grows faster
than $\log n$. For $F_t$ take a homogeneous part with at least
$Z_t/(n+1)$ terms, halving $\eps$, $\delta$ or $\lambda$ as needed.
In the knapsack polynomial substitute $z^{-a_i}X_i$ and multiply by
$z^t$. The resulting polynomial in $z$ specializes at zero to $F_t$.
For every nonzero $z$ the input rescaling is free, so by Zariski
closure the specialization increases border size by at most one.
\end{proof}

\section{Constrained integer partitions}\label{sec:partition}

Let $b_n=2k/n-1\to b\in[0,\sqrt2-1)$ and $T=a([n])$. Define
\[
 \Delta=\min_{|S|=k}|2a(S)-T|,\qquad
 Z_*=\#\{S:|S|=k,\ |2a(S)-T|\le1\}.
\]
A partition is perfect if its discrepancy is at most one. Put
\[
 \kappa(b)=\HH((1+b)/2,1/4)
 =\min_{\zeta,\eta}\left(\frac{b\eta}{\ln2}
      +\int_0^1 g_{\zeta,\eta}(x)\,dx\right),\qquad
 g_{\zeta,\eta}(x)=\log(2\cosh(\zeta x+\eta)).
\]
Taking $\theta=-2(\eta,\zeta)/\ln2$ gives the curve $\kappa_c$ of
Borgs, Chayes, Mertens and Pittel~\cite[(1.2)--(1.5)]{BCMP}. They
proved existence below $\kappa_-$ and nonexistence above $\kappa_c$.
They conjectured that $\kappa_c$ marks both the loss of perfect
partitions and the onset of uniqueness. They also predicted the
optimal discrepancy exponent and a window at least of order
$n^{-1/2}$ in $(\log M)/n$ for positive bias~\cite[Remarks 2.2 and
2.4, Section~9.1]{Phase}.

For the unconstrained transition see~\cite{BCP}. Bovier and
Kurkova~\cite{BK} prove Poisson limits for equal group sizes,
including an integer model for sufficiently large $M$. Pittel~\cite{P}
studies multiway partitions without prescribed sizes. For numerical
experiments with prescribed bias see~\cite[Fig.~5]{Wang}.

\begin{corollary}\label{cor:partition}
Under the sampling assumptions of Theorem~\ref{th:main}, suppose
$b_n\to b\in[0,\sqrt2-1)$ and $(\log M)/n\to\alpha<\infty$. Put
$W=H_a(k/n,T/(2nM))$ and $D_*=\log M-W$. With high probability
\begin{equation}\label{eq:pair}
 \log(1+Z_*)=(-D_*)_++O(\log n),\qquad
 \log(1+\Delta)=(D_*)_++O(\log n).
\end{equation}
If $\alpha<\kappa(b)$, with high probability
$Z_*=2^{(\kappa(b)-\alpha+o(1))n}$ and the layers at
$\lfloor T/2\rfloor,\lceil T/2\rceil$ satisfy~\eqref{eq:rate}.
If $\alpha>\kappa(b)$, with high probability the optimum is unique
up to complementation and $\Delta=2^{(\alpha-\kappa(b)+o(1))n}$.

For $b>0$ suppose $\log M=n\kappa(b_n)+z\sqrt n+o(\sqrt n)$.
At the minimizer for $b$ let $\sigma_b^2$ be the variance of
$g_{\zeta,\eta}(U)$ for $U$ uniform on $[0,1]$. For
$Y\sim N(0,\sigma_b^2)$,
\[
 \PP(Z_*>0)\longrightarrow\PP(Y>z),\qquad
 \frac{(\log(1+Z_*),\log(1+\Delta))}{\sqrt n}
 \ \Longrightarrow\ \big((Y-z)_+,(z-Y)_+\big).
\]
In this window, with high probability either both rounded targets
have at least $2^{n^{1/3}}$ solutions and satisfy~\eqref{eq:rate},
or $\Delta>1$ and the optimum is unique up to complementation.
\end{corollary}
\begin{proof}
Fix $L=C\log n$ for large $C$. The arguments of $H_a$ converge to
an interior point. Hence $W/n\to\kappa(b)$ in probability and we may
use $H_{a,A}$ throughout for large fixed $A$, since the cap is inactive
with high probability. The count in~\eqref{eq:pair} follows at each
rounding separately by~\eqref{eq:emp}, as rounding changes the capped
entropy by $O_A(1/M)$.

Couple all ranges $m$ by $a_i(m)=\lceil mU_i\rceil$ with common
independent continuous uniforms. Apply~\eqref{eq:emp} at half the
respective totals simultaneously for the dyadic $m\le M$ with
$\log m\ge n\kappa(b)/2$. There are $O(n)$ ranges, each with failure
probability $O(n^{-4})$ by Theorem~\ref{th:entropy}. Hoeffding's
inequality puts all the arguments in one compact interior neighborhood
except with exponentially small probability.
The capped entropies differ from $W$ by $O_A(n/m)$ since each
normalized entry changes by at most $1/m$. If $D_*\le-L$, both
original targets are attained. Otherwise take
$m=2^{\lfloor W-2L\rfloor}$, in the indicated range with high
probability. A perfect partition there gives
$\Delta\le(n+1)M/m\le 2^{(D_*)_++3L}$ here.

For the lower bound and uniqueness, condition on the bin labels of
Section~\ref{sec:upper}. Compute $\widehat W$ at the midpoints and their own half
total with the same cap. Then $|\widehat W-W|=O_A(1)$. Consider
labels with $\widehat W\ge n\kappa(b)/2$ and
$D'=\log M-\widehat W>9L$. Put $V=2^{D'-L}$ and $B=2^{D'+4L}$.
At most $2^{\widehat W+O_A(1)}$ sign vectors $2\one_S-\one$ with
$|S|=k$ can have discrepancy at most $B$. Indeed their midpoint sums
are within $O(1+B/M)=O(1)$ of the normalized midpoint half total,
so the product mass argument of Lemma~\ref{lem:up} applies.

One pivot bounds the probability of discrepancy at most $V$ for a
fixed vector by $O(nV/M)$. For two nonproportional vectors, a tie
at discrepancy at most $B$ has probability $O(n^2B/M^2)$ by two
pivots and $O(B)$ possible signed value pairs. Summing gives
$O(n2^{-L}+n^2 2^{-D'+4L})=o(1)$. Thus for $D_*>10L$ the optimum
is unique up to complementation and $\log\Delta=D_*+O(L)$.
For smaller $D_*$ the upper bound suffices for~\eqref{eq:pair}.
This proves the assertions away from the transition.

Finally $W$ is the minimum of $nb_n\eta/\ln2+\sum_i g_{\zeta,\eta}(x_i)$
on the transformed ball. Evaluating at the population minimizer for
$b_n$ costs $O_{\PP}(1)$. The gradient there is $O_{\PP}(\sqrt n)$
and the Hessian is bounded below by $cnI_2$ on the ball with high
probability, by convergence of the empirical second moments.
The population minimizers converge by strict convexity. The central
limit theorem for bounded independent summands gives
$(W-n\kappa(b_n))/\sqrt n\Rightarrow Y$, since discretization changes
the means by $O(1/M)$. For $b>0$ the moment equations force
$\zeta\ne0$, so $\sigma_b>0$. Thus $\PP(|D_*|\le2n^{1/3})\to0$.
Apply~\eqref{eq:pair}, the count at each rounding and
Theorem~\ref{th:entropy} to obtain the claims.
\end{proof}

\paragraph{Optimal vertices of the relaxation.}
Under the hypotheses of Corollary~\ref{cor:partition} consider the
linear program of \cite[(8.1), Remark~8.1]{Phase}
\[
 \min e,\qquad -e\le a\cdot\sigma\le e,\quad
 \sum_i\sigma_i=2k-n,\quad -1\le\sigma_i\le1.
\]
Call coordinate $i$ interior if $|\sigma_i|<1$. Let $F_n^{\rm LP}$
be the fraction of vertices of the optimal face at which deleting
the interior coordinates leaves an optimal integer partition of the
remaining entries with the same bias $2k-n$. With high probability,
\[
          \log F_n^{\rm LP}=-\min\{W,\log M\}+O(\log n).
\]
Indeed the relaxed minimum is zero by the interior margin, and the
entries are distinct with high probability. At a vertex at most two
coordinates are interior, by the two equations, and parity rules out
one. Two interior coordinates $i,j$ must sum to zero. A remaining
sign vector of the prescribed bias extends uniquely to such a vertex
exactly when its absolute discrepancy is less than $|a_i-a_j|$.

The total number of vertices is $2^{W+O(\log n)}$. For the upper bound,
replace the two interior coordinates by opposite signs. The resulting
discrepancy is at most $2M$, so the product mass bound gives at most
$2^{W+O(1)}$ choices per pair. This bound also covers the integral
vertices. For the lower bound remove the minimum
and maximum entries. Apply~\eqref{eq:exchange} to the remaining
normalized entries at cardinality $k-1$ and half their sum. The margin
persists, and deleting two entries changes the bounded objective by
$O(1)$. The resulting discrepancies are at most the range of the
remaining integers, strictly less than the removed difference.

The number of qualifying vertices is $2^{(W-\log M)_++O(\log n)}$.
For each deleted pair there are at most two signed optimal values,
so after replacing the pair by opposite signs use~\eqref{eq:emp} at
the corresponding full targets, within $O(M)$ of $T/2$. This also
bounds the integral vertices. If $W-\log M$ exceeds a sufficiently
large multiple of $\log n$, remove the first two entries instead.
Their difference exceeds one with high probability, and
\eqref{eq:emp} on the independent remaining sample gives the required
number of perfect partitions, all extendible. Otherwise one qualifying
vertex suffices. The optimum after removing the extremes already
meets the strict discrepancy test by the preceding construction.
\paragraph{Acknowledgment.}
OpenAI's GPT-6.3 Astra assisted with the research and writing.

\end{document}